\documentclass[12pt]{article}

\makeatletter

\RequirePackage{xparse}
\RequirePackage{xspace}
\RequirePackage{xcolor}

\RequirePackage{amsmath}
\RequirePackage{graphicx}

\RequirePackage{indentfirst}

\definecolor{LinkColor}{rgb}{0.06,0.31,0.55}
\definecolor{CiteColor}{rgb}{0.0,0.55,0.0}
\definecolor{UrlColor}{rgb}{0.55,0.28,0.55}

\ExplSyntaxOn

\cs_new_protected:Npn \__yurie_light_xspace:
{
    \mode_if_math:TF
    {}
    { \peek_catcode:NTF a { \c_space_tl } { } }
}

\cs_new_protected:Npn \__yurie_only_onedot:
{
    \peek_meaning:NTF .
    { }
    { .\null }
}

\ExplSyntaxOff

\newcommand{\affiliation}[2]{{\centering${}^{#1}${\itshape\small#2}\par}}
\newcommand{\email}[1]{{\centering\ttfamily#1\par}}

\RequirePackage{geometry}
\RequirePackage{enumitem}
\setlist{leftmargin=*,topsep=0pt}
\setlist[1]{labelindent=\parindent}
\RequirePackage{hyperref}
\hypersetup{linktoc=all,colorlinks=true,linkcolor=LinkColor,citecolor=CiteColor,urlcolor=UrlColor}
\makeatother

\makeatletter

\RequirePackage{xparse} 
\RequirePackage{xspace} 
\RequirePackage{xcolor} 

\RequirePackage{amsmath}
\RequirePackage{amssymb}
\RequirePackage{mathtools}

\RequirePackage{mathrsfs} 

\RequirePackage{mathdots}

\RequirePackage{mleftright}

\DeclareFontFamily{U}{jkpmia}{\skewchar\font=127}
\DeclareFontShape{U}{jkpmia}{m}{it}{<->s*[1.0] jkpmia}{}
\DeclareFontShape{U}{jkpmia}{bx}{it}{<->ssub * jkpmia/m/it}{}
\DeclareMathAlphabet{\mathfrakalt}{U}{jkpmia}{m}{it}

\DeclareFontFamily{U}{mathx}{\skewchar\font=127}
\DeclareFontShape{U}{mathx}{m}{n}{<-> mathx10}{}
\DeclareSymbolFont{mathx}{U}{mathx}{m}{n}
\DeclareMathAccent{\widecheck}{0}{mathx}{"71}

\DeclareFontFamily{U}{txmia}{\skewchar\font=127}
\DeclareFontShape{U}{txmia}{m}{it}{<->s*[1.0] txmia}{}
\DeclareFontShape{U}{txmia}{bx}{it}{<->ssub * txmia/m/it}{}
\DeclareSymbolFont{lettersA}{U}{txmia}{m}{it}
\DeclareMathSymbol{\phiup}{\mathord}{lettersA}{30}

\DeclareFontFamily{U}{bbold}{}
\DeclareFontShape{U}{bbold}{m}{n}{<-> bbold10}{}
\DeclareSymbolFont{bbold}{U}{bbold}{m}{n}
\DeclareMathSymbol{\id}{\mathord}{bbold}{"31}

\DeclareFontFamily{U}{rsfs}{\skewchar\font=127}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6> rsfs5 <6-8> rsfs7 <8-> rsfs10}{}

\newcommand{\deltaMCDim}{4}

\renewcommand{\geq}{\geqslant}

\renewcommand{\leq}{\leqslant}

\newcommand{\sign}[1]{\operatorname{sign}\mleft(#1\mright)}
\newcommand{\step}[1]{\operatorname{\theta}\mleft(#1\mright)}
\newcommand{\deltaD}[1]{\operatorname{\delta}\mleft(#1\mright)}
\newcommand{\deltaC}[1]{\operatorname{\delta_{\mathbb{C}}}\mleft(#1\mright)}
\newcommand{\deltaK}[1]{\operatorname{\delta_{\mathrm{K}}}\mleft(#1\mright)}
\newcommand{\deltaMC}[1]{\operatorname{\delta^{(\deltaMCDim)}}\mleft(#1\mright)}
\newcommand{\BigO}[1]{O\mleft(#1\mright)}
\newcommand{\SmallO}[1]{o\mleft(#1\mright)}

\newcommand{\gm}[1]{\operatorname{\Gamma}\mleft(#1\mright)}
\newcommand{\bt}[1]{\operatorname{B}\mleft(#1\mright)}
\newcommand{\mg}[2]{\operatorname{\Gamma}\mleft[\genfrac..{0pt}{}{#1}{#2}\mright]}
\newcommand{\Foa}[1]{\operatorname{{}_{0}F_{1}}\mleft(#1\mright)}
\newcommand{\Faa}[1]{\operatorname{{}_{1}F_{1}}\mleft(#1\mright)}
\newcommand{\Fba}[1]{\operatorname{{}_{2}F_{1}}\mleft(#1\mright)}
\newcommand{\Fcb}[1]{\operatorname{{}_{3}F_{2}}\mleft(#1\mright)}

\newcommand{\set}[1]{\lbrace #1 \rbrace}
\newcommand{\given}{\,\vert\,\mathopen{}}

\newcommand{\eval}[2]{\mleft. #1 \mright\vert_{#2}}
\newcommand{\evall}[2]{\mleft.\mleft( #1 \mright)\mright\vert_{#2}}

\newcommand{\ip}[1]{\langle #1 \rangle}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\ExplSyntaxOn

\tl_new:N \l__yurie_math_tmp_tl

\cs_new_protected:Npn \__yurie_math_short_sign:n #1
{
    \tl_set:Nn \l__yurie_math_tmp_tl {#1}
    \tl_replace_all:Nnn \l__yurie_math_tmp_tl {+} {\mathord{+}}
    \tl_replace_all:Nnn \l__yurie_math_tmp_tl {-} {\mathord{-}}
    \tl_use:N \l__yurie_math_tmp_tl
}

\cs_new_protected:Npn \__yurie_math_op:nn #1 #2
{
    \IfNoValueTF{#2}{ #1\mathclose{} }{ #1\mleft(#2\mright) }
}

\cs_new_protected:Npn \__yurie_math_op_star:nnn #1 #2 #3
{
    \IfNoValueTF{#3}
    { #1\mathclose{} }
    {
        #1\mleft(
            \IfBooleanTF{#2}{ \__yurie_math_short_sign:n {#3} }{ #3 }
        \mright)
    }
}

\cs_new_protected:Npn \__yurie_math_op_star_sup:nnnn #1 #2 #3 #4
{
    \IfNoValueTF{#3}
    { #1\mathclose{} }
    {
        #1 \IfNoValueF{#4}{ \sp{(#4)} }
        \mleft(
            \IfBooleanTF{#2}{ \__yurie_math_short_sign:n {#3} }{ #3 }
        \mright)
    }
}

\cs_new_protected:Npn \__yurie_math_genfrac:nnnn #1 #2 #3 #4
{
    #1\mleft[ \genfrac..{0pt}{}{#2}{#3} #4 \mright]
}

\cs_new_protected:Npn \__yurie_math_genfrac_star:nnnnn #1 #2 #3 #4 #5
{
    #1\mleft[
        \genfrac..{0pt}{}{
            \IfBooleanTF{#2}{ \__yurie_math_short_sign:n {#3} }{ #3 }
        }{
            \IfBooleanTF{#2}{ \__yurie_math_short_sign:n {#4} }{ #4 }
        }
        #5
    \mright]
}

\NewDocumentCommand{\YurieMathOp}{m g}{
    \__yurie_math_op:nn {#1} {#2}
}

\NewDocumentCommand{\YurieMathOpStar}{s m g}{
    \__yurie_math_op_star:nnn {#2} {#1} {#3}
}

\NewDocumentCommand{\YurieMathOpStarSup}{s m g g}{
    \__yurie_math_op_star_sup:nnnn {#2} {#1} {#3} {#4}
}

\NewDocumentCommand{\YurieMathGenfracStar}{s m m m m}{
    \__yurie_math_genfrac_star:nnnnn {#2} {#1} {#3} {#4} {#5}
}

\RenewDocumentCommand{\arg}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{arg}} {#1} {#2}
}

\RenewDocumentCommand{\sign}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{sign}} {#1} {#2}
}

\RenewDocumentCommand{\step}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{\theta}} {#1} {#2}
}

\RenewDocumentCommand{\deltaD}{s g g}{
    \__yurie_math_op_star_sup:nnnn {\operatorname{\delta}} {#1} {#2} {#3}
}

\RenewDocumentCommand{\deltaC}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{\delta}\sb{\mathbb{C}}} {#1} {#2}
}

\RenewDocumentCommand{\deltaK}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{\delta}\sb{\mathrm{K}}} {#1} {#2}
}

\RenewDocumentCommand{\deltaMC}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{\delta}\sp{(\deltaMCDim)}} {#1} {#2}
}

\RenewDocumentCommand{\BigO}{s g}{
    \__yurie_math_op_star:nnn {O} {#1} {#2}
}

\RenewDocumentCommand{\SmallO}{s g}{
    \__yurie_math_op_star:nnn {o} {#1} {#2}
}

\RenewDocumentCommand{\gm}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{\Gamma}} {#1} {#2}
}

\RenewDocumentCommand{\bt}{s g}{
    \__yurie_math_op_star:nnn {\operatorname{B}} {#1} {#2}
}

\RenewDocumentCommand{\mg}{s m m}{
    \__yurie_math_genfrac_star:nnnnn {\operatorname{\Gamma}} {#1} {#2} {#3} {}
}

\RenewDocumentCommand{\Foa}{g}{
    \__yurie_math_op:nn {\operatorname{{}\sb{0}F\sb{1}}} {#1}
}

\RenewDocumentCommand{\Faa}{g}{
    \__yurie_math_op:nn {\operatorname{{}\sb{1}F\sb{1}}} {#1}
}

\RenewDocumentCommand{\Fba}{g}{
    \__yurie_math_op:nn {\operatorname{{}\sb{2}F\sb{1}}} {#1}
}

\RenewDocumentCommand{\Fcb}{g}{
    \__yurie_math_op:nn {\operatorname{{}\sb{3}F\sb{2}}} {#1}
}

\cs_undefine:N \set
\cs_undefine:N \eval
\cs_undefine:N \evall
\cs_undefine:N \ip
\cs_undefine:N \norm

\DeclarePairedDelimiterX{\set}[1]{\lbrace}{\rbrace}{
    \cs_set:Npn \given { \,\delimsize\vert\allowbreak\,\mathopen{} }
    #1
}

\DeclarePairedDelimiterXPP{\eval}[2]{}{.}{\rvert}{\sb{#2}}{#1}

\DeclarePairedDelimiterXPP{\evall}[2]{}{.}{\rvert}{\sb{#2}}{
    \delimsize\lparen #1 \delimsize\rparen \!
}

\DeclarePairedDelimiter{\ip}{\langle}{\rangle}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}

\ExplSyntaxOff
\makeatother

\makeatletter

\RequirePackage{amsthm}

\RequirePackage{zref-clever}
\zcsetup{cap,abbrev,nameinlink}

\newtheoremstyle{TheoremStyle}{\parskip}{\parskip}{\itshape}{}{\bfseries}{.}{ }{}
\newtheoremstyle{RemarkStyle}{\parskip}{\parskip}{\normalfont}{}{\bfseries}{.}{ }{}

\begingroup
\theoremstyle{TheoremStyle}
\newtheorem{definition}{Definition}[section]
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}

\endgroup

\begingroup
\theoremstyle{RemarkStyle}

\endgroup

\zcRefTypeSetup{definition}{
    Name-sg=Definition,
    name-sg=definition,
    Name-pl=Definitions,
    name-pl=definitions,
    Name-sg-ab=Def.,
    name-sg-ab=def.,
    Name-pl-ab=Defs.,
    name-pl-ab=defs.,
}

\zcRefTypeSetup{theorem}{
    Name-sg=Theorem,
    name-sg=theorem,
    Name-pl=Theorems,
    name-pl=theorems,
    Name-sg-ab=Thm.,
    name-sg-ab=thm.,
    Name-pl-ab=Thms.,
    name-pl-ab=thms.,
}

\zcRefTypeSetup{lemma}{
    Name-sg=Lemma,
    name-sg=lemma,
    Name-pl=Lemmas,
    name-pl=lemmas,
    Name-sg-ab=Lem.,
    name-sg-ab=lem.,
    Name-pl-ab=Lems.,
    name-pl-ab=lems.,
}

\zcRefTypeSetup{statement}{
    Name-sg=Statement,
    name-sg=statement,
    Name-pl=Statements,
    name-pl=statements,
    Name-sg-ab=Stat.,
    name-sg-ab=stat.,
    Name-pl-ab=Stats.,
    name-pl-ab=stats.,
}

\AddToHook{env/definition/begin}{
    \zcsetup{countertype={enumi=definition}}

}

\AddToHook{env/theorem/begin}{
    \zcsetup{countertype={enumi=theorem}}

}

\AddToHook{env/lemma/begin}{
    \zcsetup{countertype={enumi=lemma}}

}

\AddToHook{env/statement/begin}{
    \zcsetup{countertype={enumi=statement}}

}

\ExplSyntaxOn

\cs_new_protected:Npn \__yurie_thm_share_counter:nn #1 #2
{
    \cs_gset_eq:cc {c@#1} {c@#2}
    \cs_gset_eq:cc {p@#1} {p@#2}
    \cs_gset_eq:cc {cl@#1} {cl@#2}
    \cs_gset:cpn {the#1} {\use:c {the#2}}
    \cs_gset:cpn {theH#1} {\use:c {theH#2}}
}

\cs_gset:Npn \theHdefinition {\thesection.\arabic{definition}}

\__yurie_thm_share_counter:nn {lemma} {definition}
\__yurie_thm_share_counter:nn {theorem} {definition}
\__yurie_thm_share_counter:nn {statement} {definition}

\ExplSyntaxOff

\makeatother

\numberwithin{equation}{section}

\allowdisplaybreaks

\newcommand{\paperAcknowledgement}{%
    \section*{Acknowledgements}%
    \addcontentsline{toc}{section}{Acknowledgements}%
    We made extensive use of AI in developing the arguments and proofs, generating the Lean 4 code, and preparing this manuscript.\par
    \global\let\paperAcknowledgement\relax
}
\let\paperAppendix\appendix
\renewcommand{\appendix}{\paperAcknowledgement\clearpage\paperAppendix}

\begin{document}


\begin{titlepage}

    \title{From the 3D Lattice Ising Model to the Ising CFT\\[1ex]
    I. A Non-Gaussian Interacting Quantum Field Theory}

    \author{Chi-Ming Chang$^{a,b,1}$, Reiko Liu$^{d,2}$, Wen-Jie Ma$^{c,d,3}$, Fengjun Xu$^{b,4}$}

    \date{}

    \maketitle\thispagestyle{empty}

    \affiliation{a}{Yau Mathematical Sciences Center (YMSC), Tsinghua University, Beijing, China}
    \affiliation{b}{Beijing Institute of Mathematical Sciences and Applications (BIMSA), Beijing 101408, China}
    \affiliation{c}{Fudan Center for Mathematics and Interdisciplinary Study, Fudan University, Shanghai 200438, China}
    \affiliation{d}{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}

    \email{${}^{1}$cmchang@tsinghua.edu.cn, ${}^{2}$reiko.antoneva@foxmail.com}
    \email{${}^{3}$wenjie.ma@simis.cn, ${}^{4}$xufengjun321@gmail.com}

    \vfill

    \begin{abstract}
We construct a nonzero subsequential scaling limit of the critical nearest-neighbor Ising magnetization field on $\mathbb{Z}^3$.
For an arbitrary positive deterministic normalization, weak convergence to a law $\mu\neq\delta_0$ implies convergence of all mixed moments along the same sequence.
The limiting Euclidean distributions satisfy the Osterwalder--Schrader axioms and the linear growth condition of OS II.
They determine a non-Gaussian scalar Wightman field in $2+1$ dimensions.
The Euclidean fourth cumulant is strictly negative for every quartet of nonzero nonnegative real Schwartz functions, and the truncated Wightman four-point distribution is nonzero.
The main lattice estimate is a uniform upper bound on the truncated bubble diagram at criticality by the square of the box susceptibility divided by the volume, up to a constant.
We also obtain a two-sided comparison of the negative spin cumulant with the smallest of the three products of two-point functions in Wick's formula, uniformly over all four-site configurations.
    \end{abstract}

    \vfill

\end{titlepage}


\begingroup
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup


\newpage

\section{Introduction}\label{sec:introduction}

We construct a non-Gaussian scalar Wightman field in $2+1$ dimensions from the critical nearest-neighbor Ising model on $\mathbb{Z}^3$.
The critical magnetization field admits a nonzero subsequential scaling limit.
For any positive deterministic normalization, weak convergence to a law $\mu\neq\delta_0$ implies convergence of all mixed moments to those of that law along the same sequence of lattice spacings.
The resulting Euclidean moment distributions satisfy the Osterwalder--Schrader axioms and the growth condition of OS II \cite{Osterwalder1973,Osterwalder1975}.
They determine a unique family of Wightman distributions with a nonzero two-point function and a nonzero truncated four-point function.
Our criterion for interaction is a nonzero connected four-point function at separated Euclidean points.

Our starting point is the infinite-volume free state of the zero-field ferromagnet with unit nearest-neighbor couplings.
Aizenman, Duminil-Copin and Sidoravicius proved continuity of the spontaneous magnetization at criticality and uniqueness of the critical Gibbs state \cite{Aizenman2015}.
We take the thermodynamic limit in boxes with free boundary conditions before sending the lattice spacing to zero.

For a centered Gaussian field the four-point function is the sum of the three products of two-point functions prescribed by Wick's rule.
The Lebowitz inequality \cite{Lebowitz1974} bounds the Ising four-point function from above by this sum.
In the random-current representation the difference is expressed in terms of connectivity between two pairs of sources \cite{Aizenman1982}.
In dimensions above four, upper bounds on these connections imply Gaussianity of the scaling limit.
In dimension four Aizenman and Duminil-Copin established Gaussianity by a multiscale improvement of the tree bound \cite{Aizenman2021}.
Panis extended the Gaussianity result to a class of reflection-positive long-range models of effective dimension at least four, including examples in three dimensions \cite{Panis2026}.
For the three-dimensional short-range model, Rychkov, Simmons-Duffin and Zan studied the ratio of the critical four-point function to its Wick value using conformal bootstrap data \cite{Rychkov2017}.

For translation-invariant zero-field Ising ferromagnets with finite susceptibility $\chi$, Fernández, Fröhlich and Sokal proposed a lower bound of order $\chi^4/B$ for the integrated negative fourth cumulant, where $B$ is the bubble diagram \cite[Eq.~(14.76)]{Fernandez1992}.
Huang proved this bound for pair interactions in the free state, with coefficient $(3-\sqrt{3})/4$ in arbitrary dimension \cite[Theorem~1.1]{Huang2026}.
For the critical cubic model, Huang's one-bubble approach \cite{Huang2026,Huang2026Code} gives a pointwise lower bound along an unbounded set of dyadic radii.
The same set of radii applies to every fixed quartet of nonzero nonnegative smooth test functions with disjoint compact supports.
Our estimate holds at every sufficiently small positive lattice spacing and allows arbitrary nonzero nonnegative Schwartz test functions.
In particular the tests may coincide or have overlapping or unbounded supports.

Our principal lattice estimate controls the contribution of short distances to the bubble diagram.
We write $G(x)=\langle\sigma_0\sigma_x\rangle$ and denote the sums of $G$ and $G^2$ over the cube of radius $R$ by $\chi_R$ and $B_R$, respectively.
Duminil-Copin and Panis proved the divergence of $B_R$ in dimensions three and four \cite{DuminilCopin2025}.
In three dimensions we obtain the uniform bound
\begin{equation}\label{eq:intro-bubble}
    \inf_{R\in\mathbb{N},\,R\geq 1}\frac{\chi_R^2}{R^3 B_R}>0 .
\end{equation}
Combined with a weighted current inequality, \eqref{eq:intro-bubble} yields a two-sided estimate for the negative fourth cumulant of the spins in terms of the smallest of the three pairing products.
The comparison is uniform in the configuration of the four sites, including configurations with arbitrarily different separation scales.
For smeared fields the corresponding lower bound is proportional to the product of the four standard deviations.
The ratio of the negative cumulant to this product is independent of the normalization.

Qiu proved rotational invariance of subsequential two-point limits with box susceptibility normalization for a class of cubic lattice models \cite{Qiu2026}.
For the critical Ising magnetization field we establish rotational invariance at every order by analytic continuation in the rotation angle.
We also prove clustering for Schwartz functions of several variables and the existence of a positive-time test function with strictly positive Osterwalder--Schrader norm for the same limiting law.
For nonzero nonnegative tests supported in disjoint time intervals, the strict fourth-order inequality detects a connected correlation away from all coincidence diagonals.
Uniqueness of the holomorphic continuation from the real-time boundary then excludes Wick factorization for the Wightman distributions of this same law.

We have formalized the results of Section~\ref{sec:statement} in Lean~4.
The repository containing the proofs will be made public.

\section{Statement}\label{sec:statement}

\subsection{The critical Ising model}\label{sec:model}

The finite-volume model on $Q_R=[-R,R]^3\cap\mathbb{Z}^3$ has spins $\sigma_x\in\{-1,1\}$ and Gibbs weight proportional to $\exp(\beta\sum_{\langle x,y\rangle}\sigma_x\sigma_y)$.
For free boundary conditions the sum counts each internal nearest-neighbor bond once.
For plus boundary conditions it also includes the crossing bonds, with exterior spin $+1$.
The critical inverse temperature is
\begin{equation}\label{eq:critical}
  \beta_c=\inf\bigl\{\beta\geq 0 :
    \lim_{R\to\infty}\langle\sigma_0\rangle_{Q_R,\beta}^{+}
    \text{ exists and is positive}\bigr\}.
\end{equation}
A \emph{critical free state} $\nu$ is a probability law on spin configurations on $\mathbb{Z}^3$ whose finite cylinder probabilities are the limits of the free-box probabilities at $\beta_c$.
The free-box limit exists and is unique as a law with these cylinder probabilities.

We equip the dual of $\mathcal{S}_{\mathbb{R}}=\mathcal{S}(\mathbb{R}^3,\mathbb{R})$ with the strong topology of uniform convergence on bounded sets and its Borel $\sigma$-algebra.
The notation $\Rightarrow$ denotes weak convergence of probability laws on $\mathcal{S}'_{\mathbb{R}}$.
For $a>0$ and any deterministic function $z\colon(0,\infty)\to(0,\infty)$, the unnormalized and normalized magnetization fields are
\begin{equation}\label{eq:lattice-field}
    M_a(f)=a^3\sum_{x\in\mathbb{Z}^3}\sigma_x f(ax),
    \qquad X_a=z(a)M_a,\qquad f\in\mathcal{S}_{\mathbb{R}} .
\end{equation}
At each $a>0$ the lattice sum converges in the strong dual and defines a measurable random distribution.

We write $\mathcal{S}_{\geq 0}^{\times}$ for the set of nonzero nonnegative real Schwartz functions on $\mathbb{R}^3$.
For $p\in\mathcal{S}_{\geq 0}^{\times}$ we normalize the field to have unit variance at $p$ by setting
\begin{equation}\label{eq:variance-unit}
    Z_a(p)=\bigl(\mathbb{E}_{\nu}M_a(p)^2\bigr)^{1/2},
    \qquad Y_a^p=\frac{M_a}{Z_a(p)} .
\end{equation}
We set $Y_a^p=0$ when $Z_a(p)=0$.
For each $p$ the denominator is positive at every sufficiently small positive spacing.

Throughout, $\boldsymbol{a}=(a_j)_{j\geq 1}$ denotes an arbitrary sequence of positive real numbers tending to zero.
For $\Phi$ of law $\mu$, the law of $c\Phi$ is denoted by $D_c\mu$.
For a centered law $\mu$ we write
\begin{equation}\label{eq:standard-deviation}
    v_\mu(p)=\left(\int \omega(p)^2\,d\mu(\omega)\right)^{1/2},
    \qquad c_\mu(p)=v_\mu(p)^{-1}
\end{equation}
with $c_\mu(p)$ defined when the standard deviation is finite and strictly positive.

\subsection{Construction of a quantum field}\label{sec:construction}

A \emph{reconstruction of $\mu$} is a family $W$ of scalar Wightman distributions in $2+1$ dimensions satisfying the conditions of Section~\ref{sec:reconstruction}.
They include the OS II conditions on the moments of $\mu$, a positive-time test function with strictly positive Osterwalder--Schrader norm, the relation between these moments and $W$ by Wick rotation, and $W_1=0$, $W_2\neq 0$.

\begin{definition}[Scaling limit and Wightman reconstruction]\label{def:field-limit}
For a critical free state $\nu$, we say that $(\boldsymbol{a},z,\mu,W)$ gives a \emph{scaling limit with Wightman reconstruction} if the following conditions hold.
The laws of $X_{a_j}$ converge weakly to $\mu\neq\delta_0$.
The field $\Phi$ of law $\mu$ is centered, and for every $n\geq 0$ and $f_1,\ldots,f_n\in\mathcal{S}_{\mathbb{R}}$,
\begin{equation}\label{eq:mixed}
  \lim_{j\to\infty}\mathbb{E}_{\nu}\prod_{i=1}^{n}X_{a_j}(f_i)
      =\int\prod_{i=1}^{n}\omega(f_i)\,d\mu(\omega).
\end{equation}
The product on the right is integrable, as are the products on the left for all sufficiently large $j$.
The family $W$ is a reconstruction of $\mu$.
\end{definition}

We call $(\eta,W^p)$ a \emph{variance-normalized limit at $p$} along $\boldsymbol{a}$ if $Y_{a_j}^p\Rightarrow\eta$ and \eqref{eq:mixed} holds with $Y^p,\eta$ in place of $X,\mu$, with integrability at every $j$ and in the limit.
We also require $Z_{a_j}(p)>0$ for all sufficiently large $j$, centering of $\eta$, unit variance $\int\omega(p)^2\,d\eta(\omega)=1$, and reconstruction of $\eta$ by $W^p$.

\begin{theorem}[$\mathrm{A}_1$, existence]\label{thm:a1}
There exist a critical free state $\nu$, a sequence $\boldsymbol{a}$, a positive deterministic normalization $z$, a law $\mu$ and a family $W$ of Wightman distributions such that $(\boldsymbol{a},z,\mu,W)$ gives a scaling limit with Wightman reconstruction for $\nu$.
\end{theorem}

\begin{theorem}[$\mathrm{A}_1'$, simultaneous variance normalization]\label{thm:a1p}
For every critical free state $\nu$ there exists a tuple $(\boldsymbol{a},z,\mu,W)$ satisfying Definition~\ref{def:field-limit} with the following property.
For every $p\in\mathcal{S}_{\geq 0}^{\times}$, one has $0<v_\mu(p)<\infty$.
With $c=c_\mu(p)$, there is a family $W^p$ of Wightman distributions such that $(D_c\mu,W^p)$ is a variance-normalized limit at $p$ along $\boldsymbol{a}$ and
\begin{equation}\label{eq:all-orders}
    W_n^p(F)=c^n W_n(F)
    \qquad(n\geq 0,\ F\in\mathcal{S}((\mathbb{R}^3)^n,\mathbb{C})).
\end{equation}
\end{theorem}

\begin{theorem}[$\mathrm{A}_2$, every nonzero weak limit]\label{thm:a2}
For every critical free state $\nu$, sequence $\boldsymbol{a}$, positive deterministic normalization $z$ and law $\mu$, the hypotheses
\begin{equation}\label{eq:only-hypothesis}
    X_{a_j}\ \Rightarrow\ \mu,\qquad \mu\neq\delta_0 ,
\end{equation}
imply the existence of a family $W$ of Wightman distributions such that $(\boldsymbol{a},z,\mu,W)$ gives a scaling limit with Wightman reconstruction for $\nu$.
In particular \eqref{eq:mixed} holds along the given sequence.
\end{theorem}

\begin{lemma}[Change of normalization]\label{lem:units}
Under \eqref{eq:only-hypothesis}, for every $p\in\mathcal{S}_{\geq 0}^{\times}$,
\begin{equation}\label{eq:limiting-unit}
    z(a_j)Z_{a_j}(p)\longrightarrow v_\mu(p)\in(0,\infty).
\end{equation}
For any tuple $(\boldsymbol{a},z,\mu,W)$ satisfying Definition~\ref{def:field-limit} and any such $p$, the law $D_{c_\mu(p)}\mu$ and a family $W^p$ satisfying \eqref{eq:all-orders} give a variance-normalized limit at $p$ along the same sequence.
\end{lemma}

\subsection{Non-Gaussianity}\label{sec:non-gaussian}

For a $4\times 4$ matrix $C$ we write the sum over Wick pairings as
\begin{equation}\label{eq:wick}
    \mathcal{P}(C)=C_{12}C_{34}+C_{13}C_{24}+C_{14}C_{23}.
\end{equation}
For centered real random variables $U_1,\ldots,U_4$ the fourth cumulant is
$\kappa_4(U_1,U_2,U_3,U_4)=\mathbb{E}\prod_i U_i-\mathcal{P}((\mathbb{E}U_iU_j)_{ij})$.
We denote the cumulant for $U_i=\Phi(f_i)$ by $\kappa_\mu(f_1,f_2,f_3,f_4)$.

\begin{definition}[Non-Gaussian scaling limit and Wightman reconstruction]\label{def:non-gaussian}
We call a scaling limit and its Wightman reconstruction \emph{non-Gaussian} if they satisfy all three conditions below.
The same conditions on $\eta,W^p$ define a non-Gaussian variance-normalized limit at $p$.
\begin{enumerate}
    \item For some $f\in\mathcal S_{\mathbb R}$ the law of $\Phi(f)$ differs from every Gaussian law on $\mathbb R$, including degenerate Gaussian laws.
    \item For all $f_1,f_2,f_3,f_4\in\mathcal{S}_{\geq 0}^{\times}$,
    \begin{equation}\label{eq:strict}
        \kappa_\mu(f_1,f_2,f_3,f_4)<0 .
    \end{equation}
    \item There exist four complex Schwartz test functions $g_i$ on Minkowski space such that
    \begin{equation}\label{eq:truncated}
       W_4(g_1\otimes g_2\otimes g_3\otimes g_4)
       -\mathcal{P}\bigl((W_2(g_i\otimes g_j))_{ij}\bigr)\neq 0 .
    \end{equation}
\end{enumerate}
\end{definition}

The order within each pair in \eqref{eq:truncated} is the order in \eqref{eq:wick}.
We write $W_4^{\mathrm T}\neq 0$ for this failure of Wick factorization.

\begin{theorem}[$\mathrm{B}_1$, existence]\label{thm:b1}
There exist a critical free state $\nu$, a sequence $\boldsymbol{a}$, a positive deterministic normalization $z$, a law $\mu$ and a family $W$ of Wightman distributions such that $(\boldsymbol{a},z,\mu,W)$ gives a non-Gaussian scaling limit with Wightman reconstruction for $\nu$.
\end{theorem}

\begin{theorem}[$\mathrm{B}_1'$, simultaneous variance normalization]\label{thm:b1p}
For every critical free state $\nu$ there exists a tuple $(\boldsymbol{a},z,\mu,W)$ satisfying Definition~\ref{def:non-gaussian} with the following property.
For every $p\in\mathcal{S}_{\geq 0}^{\times}$ one has $0<v_\mu(p)<\infty$.
With $c=c_\mu(p)$, there exists a family $W^p$ of Wightman distributions satisfying \eqref{eq:all-orders} such that $(D_c\mu,W^p)$ is a non-Gaussian variance-normalized limit at $p$ along $\boldsymbol{a}$.
\end{theorem}

\begin{theorem}[$\mathrm{B}_2$, every nonzero weak limit]\label{thm:b2}
For every critical free state $\nu$, sequence $\boldsymbol{a}$, positive deterministic normalization $z$ and law $\mu$ satisfying \eqref{eq:only-hypothesis}, there exists a family $W$ of Wightman distributions such that $(\boldsymbol{a},z,\mu,W)$ gives a non-Gaussian scaling limit with Wightman reconstruction for $\nu$.
\end{theorem}

The conclusions of Definition~\ref{def:non-gaussian} hold for every reconstruction in Theorem~\ref{thm:a2}.
In particular \eqref{eq:strict} with four identical arguments implies that $\Phi(f)$ is non-Gaussian for every $f\in\mathcal{S}_{\geq 0}^{\times}$.
For $f_i\in\mathcal{S}_{\geq 0}^{\times}$ with compact supports in disjoint, strictly ordered positive-time intervals it gives a nonzero connected moment away from the coincidence diagonals.
Under the rescaling of Lemma~\ref{lem:units}, both fourth-order expressions are multiplied by $c^4$.

\subsection{Osterwalder--Schrader and Wightman conditions}\label{sec:reconstruction}

The test space at order $n$ is $\mathcal{S}_n=\mathcal{S}((\mathbb{R}^{3})^n,\mathbb{C})$.
Its subspace $\mathcal{S}_n^0$ consists of tests vanishing with all derivatives, including order zero, on every diagonal $x_i=x_j$ with $i\neq j$.
It carries the subspace topology.
Time reflection acts by $\theta(t,\mathbf{x})=(-t,\mathbf{x})$.
We use $\theta$ on all the arguments of a test, and write $(\tau_b F)(x)=F(x_1-b,\ldots,x_n-b)$.
The Schwartz seminorm used on both sides of the reconstruction is
\begin{equation}\label{eq:seminorm}
    \|F\|_k=\max_{|\alpha|\leq k}\sup_x
    \left(1+\sum_{i=1}^{n}|x_i|_2^2\right)^{k/2}
        |\partial^\alpha F(x)|.
\end{equation}

\paragraph{Schwinger distributions.}
There are complex tempered distributions $\mathcal{M}_n$ on the full joint test spaces $\mathcal{S}_n$.
They represent the integrable mixed moments of the specified law,
\begin{equation}\label{eq:full}
    \mathcal{M}_n(f_1\otimes\cdots\otimes f_n)
      =\int\prod_i\omega(f_i)\,d\mu(\omega)
    \qquad(f_i\in\mathcal{S}_{\mathbb{R}}).
\end{equation}
They are invariant under simultaneous translations and the full group $O(3)$, including on tests meeting the diagonals.
We denote the restriction of $\mathcal{M}_n$ to $\mathcal{S}_n^0$ by $S_n$.
The following are the scalar Osterwalder--Schrader conditions and the growth hypothesis used here \cite{Osterwalder1973,Osterwalder1975}.

\noindent\textbf{E0, E1, E3.} The $S_n$ are continuous and complex linear, $S_0(F)=F(\varnothing)$, and $S_n(\overline{F\circ\theta})=\overline{S_n(F)}$.
    They are invariant under translations, proper rotations and permutations of the insertions.

\noindent\textbf{E2.} For every finite sequence $F_n\in\mathcal{S}_n$ whose positive-degree terms have closed support contained in $0<t_1<\cdots<t_n$,
    \begin{equation}\label{eq:reflection}
        \operatorname{Re}\sum_{n,m}S_{n+m}
            \bigl(\overline{F_n\circ\theta}\otimes F_m\bigr)\geq 0 .
    \end{equation}
    Each reflected product belongs to $\mathcal S_{n+m}^0$.

\noindent\textbf{E4.} For every $F\in\mathcal{S}_n^0$, $H\in\mathcal{S}_m^0$ and $\varepsilon>0$ there is $L>0$ such that
    \begin{equation}\label{eq:cluster}
        |S_{n+m}(F\otimes\tau_b H)-S_n(F)S_m(H)|<\varepsilon
    \end{equation}
    whenever $b=(0,\mathbf{b})$, $|\mathbf{b}|_2>L$ and $F\otimes\tau_b H\in\mathcal{S}_{n+m}^{0}$.
    The radius is independent of direction. The two blocks may have unbounded support.

\noindent\textbf{OS II growth.} For some integer $s\geq 1$ and constants $A>0$, $\gamma\in\mathbb{R}$,
    \begin{equation}\label{eq:os-growth}
        |S_n(F)|\leq A(n!)^\gamma\|F\|_{ns}
        \qquad(n\geq 1,\ F\in\mathcal{S}_n^0).
    \end{equation}

\noindent\textbf{Nondegeneracy.} There exists a real $h\in C_c^\infty(\{t>0\})$ with strictly positive reflected pairing,
\begin{equation}\label{eq:strict-reflection}
    \int\omega(h\circ\theta)\,\omega(h)\,d\mu(\omega)>0 .
\end{equation}

\paragraph{Wightman distributions.}
A family $W$ of scalar Wightman distributions on $\mathbb{R}^{1,2}$ consists of tempered complex linear functionals on the full $\mathcal{S}_n$ with the following properties.
The involution is $F^*(x_1,\ldots,x_n)=\overline{F(x_n,\ldots,x_1)}$.
The vacuum normalization is $W_0(F)=F(\varnothing)$.
Hermiticity means that $W_n(F^*)=\overline{W_n(F)}$.
The family is invariant under translations and proper orthochronous Lorentz transformations.
For every finite sequence of joint tests, $\operatorname{Re}\sum_{n,m}W_{n+m}(F_n^*\otimes F_m)\geq 0$.
Exchanging neighboring insertions leaves $W_n$ unchanged on tests which vanish unless those two points are spacelike separated.
Spatial clustering holds as in \eqref{eq:cluster} with $W$ in place of $S$ and with arbitrary Schwartz blocks.

The open future cone is $V_+=\{(t,\mathbf{x}):t>|\mathbf{x}|_2\}$.
At order $n+1$, $W_{n+1}$ acts by a tempered distribution $w_n$ in the successive differences $\xi_j=x_{j+1}-x_j$ after integration of the test over $x_1$ at fixed $\xi$.
The spectral condition is $w_n(\widehat{\varphi})=0$ for every $\varphi\in\mathcal{S}_n$ vanishing on $\overline{V}_+^{\,n}$.
The test Fourier transform uses the Euclidean pairing with phase $-2\pi i\,x\cdot q$.

The tube of analyticity is defined by
\begin{equation}\label{eq:tube}
    \Gamma_n=\{y:y_1\in V_+,\ y_j-y_{j-1}\in V_+\ (2\leq j\leq n)\},
    \qquad \mathcal{T}_n=(\mathbb{R}^3)^n+i\Gamma_n .
\end{equation}
The conditions on the imaginary parts are vacuous for $n=0$.
At each order $W_n$ is the boundary value of a holomorphic function on $\mathcal{T}_n$ with at most polynomial growth in the real variables, uniformly on compact subsets of $\Gamma_n$ in the imaginary variables.
For a kernel $K_n$ the boundary-value convention is
\begin{equation}\label{eq:boundary}
    W_n(F)=\lim_{\epsilon\downarrow 0}\int K_n(x+i\epsilon y)F(x)\,dx
        \qquad(F\in\mathcal{S}_n,\ y\in\Gamma_n).
\end{equation}

\paragraph{Wick rotation and uniqueness.}
The Wick rotation $\iota(t,\mathbf{x})=(it,\mathbf{x})$ acts separately on each insertion.
The families $S$ and $U$ are related by Wick rotation if for each $n$ there is a function $K_n$ on the complex configuration space, holomorphic on $\mathcal{T}_n$, with boundary value $U_n$ in the sense of \eqref{eq:boundary}, such that
\begin{equation}\label{eq:wick-rotation}
    S_n(F)=\int K_n(\iota x)F(x)\,dx
       \qquad(F\in\mathcal{S}_n^0).
\end{equation}
For $0<t_1<\cdots<t_n$ the rotated configuration $\iota x$ lies in $\mathcal{T}_n$.

In a reconstruction, $W$ is related to $S$ by Wick rotation and is unique among all families of maps $U_n\colon\mathcal{S}_n\to\mathbb{C}$ related to $S$ in this way.
Moreover $W_1=0$, $W_2\neq 0$, and for some integer $w\geq 1$ and constants $A',B'>0$,
\begin{equation}\label{eq:w-growth}
   |W_n(F)|\leq A'(B')^{n^2}\|F\|_{nw}
       \qquad(n\geq 1,\ F\in\mathcal{S}_n).
\end{equation}
The two growth estimates \eqref{eq:os-growth} and \eqref{eq:w-growth} use one set of constants each across all orders.

\begin{lemma}[Uniqueness for a fixed law]\label{lem:unique}
If $W$ and $\widetilde W$ are reconstructions of the same law $\mu$, then $\widetilde W_n=W_n$ for all $n$.
\end{lemma}

\subsection{Statistical mechanics}\label{sec:sm}

The two-point function, box susceptibility and bubble diagram of the critical free state are
\begin{equation}\label{eq:chi-bubble}
    G(x)=\mathbb{E}_{\nu}[\sigma_0\sigma_x],\qquad
    \chi_R=\sum_{x\in Q_R}G(x),\qquad B_R=\sum_{x\in Q_R}G(x)^2 .
\end{equation}

\begin{theorem}[SM1, uniform bubble bound]\label{thm:sm1}
For every critical free state $\nu$ there are $c,C>0$ such that for every integer $R\geq 1$,
\begin{equation}\label{eq:sm1}
    c\,\frac{\chi_R^2}{R^3}\ \leq\ B_R\ \leq\ C\,\frac{\chi_R^2}{R^3}.
\end{equation}
\end{theorem}

For four labeled sites $x_i$ we use the notation $G_{ij}=\mathbb{E}_\nu[\sigma_{x_i}\sigma_{x_j}]$ and
\begin{equation}\label{eq:pair-min}
 \begin{aligned}
    P(x)&=\min\{G_{12}G_{34},\,G_{13}G_{24},\,G_{14}G_{23}\},\\
    J(x)&=-\tfrac12\kappa_4(\sigma_{x_1},\sigma_{x_2},\sigma_{x_3},\sigma_{x_4}).
 \end{aligned}
\end{equation}

\begin{theorem}[SM2, pointwise four-point comparison]\label{thm:sm2}
For every critical free state $\nu$ there is $c>0$ such that
\begin{equation}\label{eq:sm2}
     cP(x)\leq J(x)\leq P(x)
     \qquad\text{for every }x\in(\mathbb{Z}^3)^4 .
\end{equation}
\end{theorem}

The constant is independent of all ratios of distances.
The labels may coincide. In that case $J(x)=P(x)$.

\begin{theorem}[SM3, smeared fourth cumulant]\label{thm:sm3}
For every critical free state $\nu$ and all $f_1,\ldots,f_4\in\mathcal{S}_{\geq 0}^{\times}$, there is $c>0$ such that for all sufficiently small real $a>0$,
\begin{equation}\label{eq:sm3}
    0<\prod_{i=1}^{4}Z_a(f_i),
    \qquad
    c\prod_{i=1}^{4}Z_a(f_i)
       \leq -\kappa_4\bigl(M_a(f_1),M_a(f_2),M_a(f_3),M_a(f_4)\bigr).
\end{equation}
\end{theorem}

Theorem~\ref{thm:sm3} follows by summing a lower bound for four sites in a box of diameter $O(1/a)$.

\section{Sketch}\label{sec:sketch}

Theorems~\ref{thm:a1}--\ref{thm:a2} follow from compactness in a fixed normalization, convergence of moments, and OS II reconstruction.
The existence results in Theorems~\ref{thm:b1} and \ref{thm:b1p} require control of the fourth cumulant on a single sequence of scales.
The extension to Theorem~\ref{thm:b2} uses the uniform bubble estimate of Theorem~\ref{thm:sm1}.

\subsection{Compactness and convergence of moments}\label{sec:unit-sketch}

For the free state, monotonicity of finite spin moments under enlargement of the box follows from the ferromagnetic correlation inequalities \cite{Griffiths1967,Kelly1968}.
Expanding cylinder indicators in spin monomials gives the compatible limits.
Positive association \cite{Fortuin1971} gives monotonicity of increasing observables in the external field.
Spin-flip symmetry gives vanishing odd moments.
We use the critical two-point estimates in the form
\begin{equation}\label{eq:comparisons}
 \begin{aligned}
     q_R&=\chi_R/R^3\asymp G(Re_1),\\
     G(x)&\gtrsim_K q_R && (|x|_\infty\leq KR),\\
     G(x)&\lesssim q_R && (|x|_\infty\geq R),\\
     \chi_t/\chi_s&\lesssim (t/s)^2 && (1\leq s\leq t).
 \end{aligned}
\end{equation}
Here and below comparison constants are independent of scale. A subscript indicates dependence on a fixed parameter.
The spatial estimates use the reflection inequalities of Messager and Miracle-Sol\'e and Hegerfeldt \cite{Messager1977,Hegerfeldt1977}.
The comparison of the plus-boundary threshold with the free correlations proceeds through periodic boxes and the infrared bound \cite{Frohlich1976}.
The lower susceptibility estimate uses Simon's inequality \cite{Simon1980} with the boundary factor of Duminil-Copin and Tassion \cite{DuminilCopin2016}.
The scale comparison in \eqref{eq:comparisons} is the sliding-scale infrared bound of \cite[Theorem~5.6]{Aizenman2021}.

For every $p\in\mathcal{S}_{\geq 0}^{\times}$ the estimates \eqref{eq:comparisons} imply $Z_a(p)^2\asymp_p q_R$ for $R=\lceil a^{-1}\rceil$ and small $a$.
The lower bound follows by restricting the two sums to a cube on which $p$ is bounded below by a positive constant.
The upper bound follows by partitioning space into cubes of fixed physical size and summing the $L^2$ norms with a rapidly decreasing envelope.
The even spin moments are bounded above by sums over pairings, with repeated sites allowed.
Applied to absolute test values, this supplies higher moments for uniform integrability.
The same bounds with joint Schwartz weights control the moment functionals in the seminorms of \eqref{eq:os-growth}.
The compactness argument, related to \cite[Lemma~2.2]{Sokal1982}, uses Hermite coordinates.
The variance bounds imply tightness in a weighted sequence space mapping continuously to the strong dual.
One obtains relative sequential compactness for $Y^p$ along any vanishing mesh and convergence of every mixed moment whenever its law converges.

Under the hypotheses of Theorem~\ref{thm:a2}, each $p\in\mathcal{S}_{\geq 0}^{\times}$ gives the following identity for all sufficiently large $j$,
\begin{equation}\label{eq:scale-decomposition}
    X_{a_j}=r_jY_{a_j}^p,\qquad r_j=z(a_j)Z_{a_j}(p).
\end{equation}
Every subsequence of the variance-normalized laws has a further weakly convergent subsequence, and the limiting variance at $p$ is one.
Divergence of $r_j$ to infinity along such a subsequence would imply $X_{a_j}/r_j\Rightarrow\delta_0$, contradicting the unit variance of the limit.
If $r_j$ tended to zero, the product in \eqref{eq:scale-decomposition} would converge in law to zero.
For a finite positive cluster value $r$, comparison of the two limiting laws at $p$ gives $r^2=v_\mu(p)^2$.
This identifies the same positive number on every subsequence and gives \eqref{eq:limiting-unit}.
Consequently $Y_{a_j}^p\Rightarrow D_{c_\mu(p)}\mu$ along the full original sequence.
Multiplying the normalized moments by $r_j^n$ gives \eqref{eq:mixed}.

The reduction to reciprocal integer spacings uses a fixed compactly supported test function $p\in\mathcal{S}_{\geq 0}^{\times}$.
For $N_j=\lceil a_j^{-1}\rceil$ and $\lambda_j=a_jN_j$ we have $\lambda_j\to 1$ and the exact identity
\begin{equation}\label{eq:dilation}
    M_{a_j}(f)=\lambda_j^3 M_{1/N_j}\bigl(f(\lambda_j\,\cdot)\bigr).
\end{equation}
After variance normalization the cell factor cancels.
Continuity of dilation in Schwartz space and the uniform moment bounds control both the moving test and the change of denominator.
The law obtained with this test function therefore also occurs at reciprocal integer spacings.
A strictly increasing subsequence of the radii suffices to establish symmetry and positivity of the prescribed law, while \eqref{eq:mixed} holds on the original sequence.

\subsection{Euclidean invariance and reconstruction}\label{sec:os-sketch}

Joint lattice moment measures, tested against real tensors, have the limits in \eqref{eq:full}.
Density of the complex span of those tensors fixes the joint distributions.
The pairing bound reduces the control of concentration at collisions to a two-point estimate.
In particular a fixed fraction of $\chi_R$ lies outside $Q_{\lfloor R/2\rfloor}$, by the lower bound in \eqref{eq:comparisons} on the outer shell.
Iteration suppresses mass near the diagonals.
The same lower comparison applied to two reflected small boxes a positive distance apart gives \eqref{eq:strict-reflection}.

Lattice reflection positivity in coordinate and diagonal planes yields positive forms for groups of insertions separated by a strict cut.
The translation operators across strict cuts give analytic continuations of the separated moment kernels.
The key angular estimate for a rotation in a coordinate plane is a bound of the form
\begin{equation}\label{eq:angle}
     |H(\alpha+ib)|\leq C_x(1+|b|)e^{3|b|}.
\end{equation}
For a prescribed real angle and almost every separated tuple $x$, an entire function $H$ interpolates the kernel at zero and at that angle, as well as on a dense set of angles and their quarter turns.
The growth estimate is obtained inductively in even order.
Splitting off the two middle insertions in a time ordering leaves two clusters whose norms are controlled by the previous order.
The dependence on the imaginary angle in \eqref{eq:angle} comes from regularizing the two middle insertions.
Odd moments vanish by spin flip.

Cubic symmetry gives period $\pi/2$ by analytic uniqueness.
Its first possible nonconstant Fourier mode has frequency four, whereas the exponent in \eqref{eq:angle} is three.
Shifting the contour in the imaginary direction shows that every nonconstant Fourier coefficient vanishes.
Removing the collision cutoff extends rotation invariance to the full moment distributions.

Conditioning on the spins in a lattice reflection plane gives positivity for tests on one side.
One passes first to product tests and then to the ordered joint tests of \eqref{eq:reflection}.
Decay of cross correlations between separated compact blocks gives clustering for truncated polynomial observables.
The even moment bounds allow removal of the truncation.
Extension to Schwartz functions of several variables requires an approximation uniform in the translation parameter, since translations are not equicontinuous in the Schwartz topology.

For a joint test $F$ of degree $n$ we define
$Q_n(F)=\mathcal{M}_{2n}(\overline F\otimes F)$.
On the span of products the Cauchy--Schwarz inequality for the field law gives
\begin{equation}\label{eq:uniform-cluster}
    |\mathcal{M}_{n+m}(F\otimes\tau_b H)|^2
      \leq Q_n(F)Q_m(H) .
\end{equation}
Translation invariance removes $b$ from the right side.
Hermite tensor approximation and continuity extend this estimate to arbitrary joint tests.
The resulting uniform bound on both approximation errors gives clustering for $\mathcal M$ and hence \eqref{eq:cluster} whenever $F\otimes\tau_b H\in\mathcal S_{n+m}^0$.

The OS II reconstruction theorem \cite{Osterwalder1975} now gives the unique Wightman distributions related to $S$ by Wick rotation, with the growth bound \eqref{eq:w-growth}.
Centering and uniqueness give $W_1=0$.
A common time translation of the two factors in \eqref{eq:strict-reflection} places their supports in the ordered positive-time region, so the two-point kernel is nonzero inside the tube.
The uniqueness theorem for holomorphic functions with zero distributional boundary value excludes $W_2=0$.
The full joint moments are determined by $\mu$, so restriction and uniqueness also give Lemma~\ref{lem:unique}.
Multiplication in degree $n$ by $c^n$ preserves the two growth conditions, the Wick rotation identities and positivity.
This gives the simultaneous normalization in Theorem~\ref{thm:a1p}.

\subsection{Non-Gaussianity along a common subsequence}\label{sec:selected}

Theorems~\ref{thm:b1} and \ref{thm:b1p} follow from a fourth-order estimate along a sequence of record values of the rescaled susceptibility.
For a finite set $D$ and coefficients $f_x\geq 0$, we write $Y=\sum_{x\in D}f_x\sigma_x$ and $V=\mathbb{E}_\nu Y^2$.
Counting sites in the intersection of two random-current clusters gives
\begin{equation}\label{eq:selected-bound}
   V^4\leq
    9\left(\sum_{x\in D}f_x^2\right)^2
    \left(\sum_{x,y\in D}G(x-y)^2\right)
    \bigl(3V^2-\mathbb{E}_\nu Y^4\bigr).
\end{equation}
For some $\delta>0$ the quantity $\chi_R^2/R^{3+\delta}$ is unbounded.
This growth estimate follows from the tent argument below with a pointwise estimate for the last correction.
At a record radius $R$ for this quantity, the contribution of a dyadic shell at scale $s\leq R$ to $B_R$ is bounded by a constant times $(s/R)^\delta\chi_R^2/R^3$.
Summing over the shells gives the bound \eqref{eq:sm1} on the truncated bubble diagram at the record radii.
For a fixed compactly supported $p\in\mathcal{S}_{\geq 0}^{\times}$, \eqref{eq:selected-bound} bounds the fourth cumulant of $Y_{1/R}^p(p)$ above by a strictly negative constant.
Compactness and convergence of moments yield a limit with $\kappa_\mu(p,p,p,p)<0$.

The negative of the truncated Euclidean four-point function is a nonnegative measure with no mass on the coincidence diagonals.
Its density is real analytic on the configuration space of distinct points.
If $\kappa_\mu(f_1,f_2,f_3,f_4)=0$ for some $f_i\in\mathcal S_{\geq 0}^{\times}$, positivity would force the density to vanish on a product of open sets with disjoint closures on which the respective $f_i$ are positive.
Continuation in one insertion at a time, avoiding the other three points, would then force it to vanish everywhere off the diagonals.
This contradicts $\kappa_\mu(p,p,p,p)<0$.

Equation~\eqref{eq:wick-rotation} supplies the kernels $K_4$ and $K_2$ at orders four and two.
On the four-point tube the function
\begin{equation}\label{eq:analytic-truncation}
    K_4(z)-\sum_{ij\mid kl}K_2(z_i,z_j)K_2(z_k,z_l)
\end{equation}
is holomorphic. The sum runs over the three ordered pairings in \eqref{eq:wick}.
Every indicated pair belongs to the two-point tube since sums of future timelike increments are future timelike.
Smearing this difference against four nonzero nonnegative smooth test functions with compact supports in strictly ordered positive-time intervals gives the strictly negative value in \eqref{eq:strict}.
If Wick factorization held on all real-time product tests, the boundary value of \eqref{eq:analytic-truncation} would vanish on their compactly supported subfamily.
The paired terms factor under the boundary limit because their two sets of variables are disjoint.
Tensor density and boundary uniqueness would force the holomorphic difference to vanish inside the tube.
This gives \eqref{eq:truncated} for the reconstruction of the same law.

\subsection{Four-point correlation inequalities}\label{sec:fixed}

Theorems~\ref{thm:sm2} and \ref{thm:sm3} follow from Theorem~\ref{thm:sm1} and a current inequality with four fixed sources.
For $a_i(u)=G(u-x_i)$ we define
$H_{ij}(u,v)=a_i(u)a_j(v)+a_i(v)a_j(u)$.
For nonnegative weights $b$ of finite support the estimate we use is
\begin{equation}\label{eq:four-end}
 \begin{aligned}
  \left(\sum_u b_u\prod_{i=1}^{4}a_i(u)\right)^2
   &\leq \tfrac32 J(x)\sum_{u,v}b_u b_v G(v-u)^2\\[-2pt]
   &\hspace{18mm}{}\times\sum_{ij\mid kl}H_{ij}(u,v)H_{kl}(u,v).
 \end{aligned}
\end{equation}
The derivation uses the switching identities of \cite{Griffiths1970,Aizenman1982}.
In a finite box the three pairings index a disjoint union of current configurations.
At a site common to the two source clusters, switching sources leaves at least two eligible choices of partner for the first label.
The first moment of the weighted number of sites in the intersection is therefore at least twice the sum on the left before squaring.
The total mass of the meeting events in these experiments is bounded by $6J$.
For the second moment, two possible orders of visiting $u,v$ on each side give the factors $H_{ij}$ and $H_{kl}$, each with one connecting correlation $G(v-u)$.
Cauchy--Schwarz on the disjoint union gives the coefficient $6/2^2$ in \eqref{eq:four-end}.
Free exhaustion at fixed labels and fixed weights passes the inequality to the lattice.

For configurations of diameter at most $KR$, we take $b$ to be the indicator of a cube of diameter at most $R$ and volume comparable to $R^3$, at distances comparable to $R$ from all four sites.
The comparison constants may depend on $K$.
All four factors $a_i$ are comparable to $q_R$ there.
The double sum of $G(v-u)^2$ over the cube is bounded by $C R^3B_R$.
The two sides of \eqref{eq:four-end} give
\begin{equation}\label{eq:one-scale}
     J(x)\gtrsim_K \frac{R^3 q_R^4}{B_R}
                  \gtrsim_K q_R^2 .
\end{equation}
The second inequality follows from Theorem~\ref{thm:sm1}.

For each $f_i$ there is a small cube in physical coordinates where $f_i$ has a positive lower bound.
At $R=\lceil a^{-1}\rceil$ the lattice sites in the four cubes have diameter at most $KR$ for a fixed $K$.
The sum of $a^3 f_i(ax)$ in the $i$th cube is bounded below uniformly for small $a$.
Each lattice fourth cumulant is nonpositive, so restricting the four sums to those cubes gives a lower bound of order $q_R^2$.
The product of the four standard deviations is at most a constant times $q_R^2$.
This is the direct lattice argument for Theorem~\ref{thm:sm3}.

Under the hypotheses of Theorem~\ref{thm:b2} the estimate \eqref{eq:sm3} can be multiplied by $z(a_j)^4$ at $a=a_j$.
Equation~\eqref{eq:mixed} applies to the fourth moment and to every factor in the Wick sum.
Lemma~\ref{lem:units} identifies all four factors on the other side, giving
\begin{equation}\label{eq:transfer}
    -\kappa_\mu(f_1,f_2,f_3,f_4)
        \ \geq\ c\prod_{i=1}^4 v_\mu(f_i)>0 .
\end{equation}
The argument with \eqref{eq:analytic-truncation} applies to the reconstruction already supplied by Theorem~\ref{thm:a2}.

For Theorem~\ref{thm:sm2}, we label a closest pair $1,2$ and order the other sites by increasing distance from $x_1$.
The two relevant radii are $R=\max\{2,|x_3-x_1|_\infty\}$ and $T=\max\{2,|x_4-x_1|_\infty\}$.
On a cube of side comparable to $R$ displaced from $x_1$ away from $x_4$ in each coordinate, $a_1,a_2,a_3$ are comparable to $q_R$ and $a_4$ to $q_T$.
Applying the bubble bound at the smaller radius gives $J\gtrsim q_Rq_T$.
The product $G_{13}G_{24}$ is at most a constant times $q_Rq_T$, since $|x_4-x_2|_\infty\geq |x_4-x_1|_\infty/2$.
Switching bounds $J$ above by each pairing product.
Repeated labels also admit the direct identity $J(x_1,y,y,x_4)=G(y-x_1)G(x_4-y)$.

\subsection{Uniform bound on the bubble diagram}\label{sec:bubble}

We write $D_r=\chi_r^2/r^3=r^3q_r^2$ and $\ell_r=B_r/D_r$.
The lower bound in \eqref{eq:sm1} follows from Cauchy--Schwarz and $|Q_r|\leq 27r^3$.
For the upper bound we argue by contradiction, assuming that $\ell_r$ is unbounded.

\paragraph{Inverse covariance and exact refinement.}
The inverse covariance form on finitely supported lattice functions and the tensor product of linear splines are given by
\begin{equation}\label{eq:energy}
   \mathcal{E}(v)=\sup_{u\text{ of finite support}}
       \{2\langle u,v\rangle-\langle u,Gu\rangle\},
   \qquad
   T_s(x)=\prod_{i=1}^3(1-|x_i|/s)_+ .
\end{equation}
Here $G$ acts by convolution and the pairing uses counting measure.
The energy of $T_s$ is comparable to $Y_s=s^3/\chi_s$.
Folding a sourceless current in a large symmetric box across a coordinate plane produces a random set $\mathcal{A}$ of sites connected to the plane in the union of the two halves.
The reflection argument uses the reflected switching identity of \cite[Lemma~2.3]{DuminilCopin2025}. An earlier application of reflected currents appears in \cite{Aizenman2019}.
For a translate $v$ of the tent $T_s$ we consider approximations $u$ supported in the positive half-box outside $\mathcal{A}$, with mean error $\mathbb{E}\mathcal{E}(v-u)$.

There are a fixed integer $m$ and $\varepsilon>0$ such that, at even scales $s$ with
\begin{equation}\label{eq:outer-slow}
     \chi_{sm^4}\leq 4m^7\chi_s ,
\end{equation}
one cannot achieve cost at most $\varepsilon Y_s$ for every coordinate plane and every center at depth at least $3s/2$.
The obstruction comes from the exact refinement identity
\begin{equation}\label{eq:tent-refinement}
    T_{ls}=\sum_{p\in Q_l}T_l(p)\,\tau_{sp}T_s,\qquad l\in\mathbb{N},\ l\geq 1 .
\end{equation}
Reflection converts an upper bound on the mean error into an upper bound on the inverse-covariance pairings of separated tents.
With only nearby translates contributing appreciably in \eqref{eq:tent-refinement}, the leading term is a multiple of $\|T_l\|_{\ell^2}^2$, of order $l^3$, up to an error controlled by first differences.
Condition \eqref{eq:outer-slow} forces a positive leading contribution at $l=m^4$.
At a larger fixed multiple of that scale the cubic growth conflicts with the quadratic upper comparison for $Y_{ls}$.
This argument uses the covariance of the original lattice at all intermediate scales.

\paragraph{Dyadic records.}
For a small exponent $\delta>0$, a dyadic radius $r$ is a record if $B_r/r^\delta$ dominates all its earlier dyadic values.
At such a radius the last shell contains at least $(1-2^{-\delta})B_r$ and costs at most a constant times $D_r$.
Thus $\ell_r$ is bounded in terms of $\delta$ at the record itself.

For every sufficiently large even integer $d$ and $L>1$ sufficiently close to one, there exists $\delta\in(0,1/4)$ such that for any fixed buffer multiple $M$ the unboundedness of $\ell_s$ yields arbitrarily long chains
\begin{equation}\label{eq:chain}
   s_j=t\,d^{16(N-j)}\quad(0\leq j\leq N),\qquad
   s=s_0,\qquad Mr\leq t<d^{16}Mr ,
\end{equation}
starting at a large outer scale $s$ satisfying \eqref{eq:outer-slow} and ending above an arbitrarily large record $r$.
Along the chain one has
\begin{equation}\label{eq:chain-bound}
     \chi_s\lesssim (s/s_j)^{3/2}L^j\chi_{s_j},
     \qquad
     D_s/D_r\lesssim_M L^{2N}.
\end{equation}
The endpoints are selected by a maximum of the power-normalized bubble and a subsequent minimum of the power-normalized susceptibility.
The growth estimate in Section~\ref{sec:selected} supplies arbitrarily large records.
The length $N$ can be chosen after fixing $M$ and its associated constants.

\paragraph{Magnetization with plus boundary conditions.}
We denote the magnetization at the origin with plus boundary at distance $r$ by $m^+(r)$.
Pei proved polynomial decay of this quantity at criticality \cite{Pei2026}.
The estimate needed here is $m^+(r)\lesssim_\delta\sqrt{q_r}$ at each record radius $r$.
In a field $hf$ with $h\geq0$ and $f\geq0$, we write $M(h)$ for the mean of $\sum_i f_i\sigma_i$ and $\Gamma_h$ for the spin covariance matrix.
The zero-field two-point function on the same finite graph $D$ is denoted by $G_D$.
For every nonnegative weight $b$,
\begin{equation}\label{eq:positive-response}
  \frac{h^3}{27}\left(\sum_i b_i(\Gamma_h f)_i^2\right)^2
    \leq \bigl(M(h)-h M'(h)\bigr)
          \sum_{i,j}b_i b_j G_D(i,j)\Gamma_h(i,j).
\end{equation}
The proof uses two independent spin copies.
Conditioning on where they agree splits the system into two induced graphs, with doubled couplings on each and the field acting only on the agreement set.
A connected-component expansion gives a common probability mixture of residual zero-field domains representing all entries of $\Gamma_h$.
The same mixture bounds $M(h)-hM'(h)$ below by $h^3/3$ times the average of the negative fourth cumulant of the weighted spin sum at zero field on those domains.
A weighted current estimate on each domain and Cauchy--Schwarz give \eqref{eq:positive-response}.
The same domain weights apply to every pair of sites in the quadratic expression on the left.

For $b=f$ we decompose the sum on the right into contributions from near and distant pairs.
At field strength a small constant times $(R^3\chi_R)^{-1/2}/\ell_R$, the resulting differential inequality bounds the response by a small multiple of $\sqrt{q_R}$.
For two nonnegative sources separated by a set of sites, we minimize the log partition function over nonnegative compensating fields subtracted on the separator.
The comparison with the two sources acting separately bounds the cost by the response on the separator.
Covering a plane by patches and applying this bound to successive magnetization levels gives a depth increment of order $1+R\ell_R$ at dyadic radius $R$.
At a record, the estimate $B_u\leq (u/r)^\delta B_r$ for earlier dyadic $u$, together with \eqref{eq:comparisons}, makes these increments summable on the required scale.
This yields the stated bound for $m^+(r)$.

\paragraph{Hitting probabilities for folded currents.}
In a finite domain $D$, a positive field in $x+Q_r$ induces a magnetization at a distant $y$ of at most $C G_D(x,y)/\sqrt{q_r}$.
We couple each of two boxes to its own auxiliary spin.
The correlation between these two auxiliary spins is bounded by $C G_D(x,y)/q_r$.
These estimates require intact buffers of a fixed multiple of $r$ at the relevant endpoints.
Sites farther away may have been deleted.
The comparison uses $G_D$ in the \emph{same} remaining domain, which is necessary for iteration.

Uniformity in the deleted sites follows from two estimates.
Among a bounded number of geometrically spaced shells there is one on which the field-induced magnetization is small compared with the square root of the local two-point scale.
Failure at every shell would give a pressure gain proportional to the number of shells, exceeding the separator bound.
An interior Harnack comparison controls the variation of the two-point function near an endpoint.
It uses the quadratic response to the separating field and an interior comparison obtained by reflecting in the faces of boxes.
The covariance bound in a field is used in the form of Ding, Song and Sun \cite{Ding2023}.

We consider a point $x$ at depth at least $s/4$, with $s\geq Mr$, and a finite set $P$ of sites in the positive half-space at distance at least $Mr$ from $x$.
In the large-volume limit the marked estimate takes the form
\begin{equation}\label{eq:marked}
 \begin{aligned}
 \mathbb{P}\bigl(\mathcal{A}\cap(x+Q_r)\neq\varnothing,\ \mathcal{A}\cap P=\varnothing\bigr)
   &\leq \frac{C}{q_r}\,
        \mathbb{P}\bigl(x\in\mathcal{A},\ \mathcal{A}\cap P=\varnothing\bigr)\\
   &\quad{}+C\frac{q_s}{q_r}\sum_{w\in P}\frac{G(w-x)^2}{q_r}+o(1).
 \end{aligned}
\end{equation}
Here the probabilities are in the same finite box and the error tends to zero as that box grows, with the observations fixed.
The decomposition according to the components issuing from the marked sites gives two contributions.
If they leave the buffer intact, switching and the bound on the correlation between the auxiliary spins give the first term.
The event that a marked component intersects the buffer is bounded using two ordinary sourceless currents.
Its probability is bounded by the square of the magnetization induced by a field in one box.
This accounts for the second term and preserves the avoidance condition in the first.

\paragraph{Energy estimate for the correction.}
The truncated mass of $\mathcal{A}$ at scale $u$ and its sum over the first $k$ scales are
\begin{equation}\label{eq:clipped}
    b_u(x)=\min\left\{1,\frac{1}{\chi_u}
       \sum_{w\in\mathcal{A}} T_u(w-x-2u e_1)\right\},
    \qquad H_k(x)=\sum_{j=1}^k b_{s_j}(x).
\end{equation}
For $x$ at depth at least $s/4$, there are constants $\alpha_0,C>0$ and $0<\rho_0<1$ such that in all sufficiently large boxes,
\begin{equation}\label{eq:point-tail}
   \mathbb{P}\bigl(x\in\mathcal A,\ H_k(x)<\alpha_0 k\bigr)
      \leq C q_s \rho_0^k,\qquad 0\leq k\leq N .
\end{equation}
In the contradiction argument the failure of \eqref{eq:sm1} supplies the vanishing shell error needed for this estimate.
Indeed the sliding-scale infrared bound for $\chi$ propagates arbitrarily small values of $\chi_u/u^2$ to all larger radii.
A positive lower bound on that ratio would already imply \eqref{eq:sm1} by shell summation.

Independent random marks in the successive windows give a conditional avoidance probability between $\exp(-H_k(x))$ and $\exp(-H_k(x)/4)$.
Averaging \eqref{eq:marked} over those marks transfers \eqref{eq:point-tail} to a bound for the whole box.
For some $\alpha>0$ and $0<\rho<1$ this gives, for the scales in \eqref{eq:chain},
\begin{equation}\label{eq:box-tail}
   \mathbb{P}\bigl(\mathcal{A}\cap(x+Q_r)\neq\varnothing,\ H_k(x)<\alpha k\bigr)
      \ \lesssim\ \frac{q_s}{q_r}\rho^k,\qquad k\leq N .
\end{equation}
The factor $q_r^{-1}$ replaces the volume cost of a union bound over sites.

At successive scales, sums of translated tents fill the target profile up to its prescribed height.
The point estimate controls the energy of this filling and its weighted gradient.
What remains at the last layer is covered by boxes of radius $r$ on which \eqref{eq:box-tail} applies.
A cutoff equal to one on each such box and zero outside its double costs order $Y_r$ per box, plus a gradient term already controlled.
There are $O((s/r)^3)$ possible boxes.
The expected box cost in units of $Y_s$ is therefore bounded by a constant times
\begin{equation}\label{eq:terminal}
    \left(\frac{s}{r}\right)^3\frac{Y_r}{Y_s}\frac{q_s}{q_r}\rho^N
       =\frac{D_s}{D_r}\rho^N
       \lesssim_M (L^2\rho)^N .
\end{equation}
The exponential rate can be fixed before choosing $L$.
We choose $L$ so that $L^2\rho<1$ before fixing the record exponent and the buffer.
Averaging over the initial layers makes the energy of the filling and its gradient contribution arbitrarily small relative to $Y_s$.
The remaining term \eqref{eq:terminal} tends to zero with $N$.
This contradicts the lower bound on the mean error from \eqref{eq:outer-slow} and \eqref{eq:tent-refinement}, establishing \eqref{eq:sm1}.

\section{Comparison with the one-bubble approach}\label{sec:comparison}

Our four-point estimate holds at all scales and for every configuration. Every nonzero scaling limit is non-Gaussian.
Huang \cite[Theorem~1.2]{Huang2026} proves $J(x)\geq c_K q_R^2$ for configurations of diameter at most $KR$ along an unbounded set of dyadic radii, where $q_R=\chi_R/R^3$.
Theorem~\ref{thm:sm2} gives the uniform two-sided bound
\begin{equation}\label{eq:comparison}
    -\kappa_4(\sigma_{x_1},\sigma_{x_2},\sigma_{x_3},\sigma_{x_4})
       \asymp \min\{G_{12}G_{34},G_{13}G_{24},G_{14}G_{23}\}.
\end{equation}
With three sites fixed and the fourth at distance $R$, this gives order $q_R$. The diameter bound alone gives a lower bound of order $q_R^2$ on the selected radii.

Huang's Corollary~1.3 gives strict negativity for four nonzero nonnegative smooth functions with disjoint compact supports along those radii.
Our bound holds at every sufficiently small spacing and passes to every nonzero weak limit under arbitrary positive deterministic normalization.
It applies to any four nonzero nonnegative Schwartz functions and implies $W_4^{\mathrm T}\neq 0$.

The proofs differ in how they control the scales.
Huang compares current colorings and, for the second class of radii, uses exact and noisy prediction to rule out a vanishing ratio $J/q_R^2$.
We prove the uniform bubble bound directly on the lattice by combining exact refinement of lattice tents with the hitting estimate \eqref{eq:box-tail} for folded currents.
The intersection estimate \eqref{eq:four-end} then gives \eqref{eq:comparison}.

\paperAcknowledgement


\begingroup\sloppy\endgroup


\end{document}